\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Multiplicity under polynomial constraints}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Stabilization and Two Asymptotic Laws for Local Multiplicities of Polynomial Systems},
  pdfkeywords={Local intersection multiplicity, polynomial systems, codimension, integral closure, jet spaces}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Stabilization and Two Asymptotic Laws for Local Multiplicities of Polynomial Systems}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
We maximize the local intersection multiplicity of a general
tuple in a family of $n$ polynomials in $n$ variables of
codimension at most $q$. All polynomials vanish at the origin.
The maximum stabilizes once every degree bound is at least $q+1$.
For fixed $n$ the stable maximum $M(n,q)$ has a limiting ratio
to $q$, given by a supremum over finite costs. For $q\ge1$ put
$U=\lfloor\sqrt q\rfloor$ and $a=q-U^2$. We prove that
$M(n,q)=M(U,q)$ whenever $n\ge U$. For all sufficiently large
$U$ and $n\ge U$ we obtain $M(n,U^2+a)=2^U+a$ for $0\le a\le3$
and $M(n,U^2+a)-2^U\le\exp(O(\sqrt a\log(a+2)))$
for $1\le a\le 2U$. Thus the ratio to $2^U$ tends uniformly to one,
whereas the ratio to $2^{\sqrt q}$ has limit set $[1/2,1]$.
These results establish Pukhlikov's fixed-dimensional conjecture
and disprove the unrounded limit in his growing-dimensional
conjecture. The proofs use truncated arcs, ramified substitutions
and a multiplicity estimate on the blowup of the origin.
\end{abstract}


\section{The two limits}\label{sec:mult}

For square systems vanishing at the origin, the locus of linear
corank at least $u$ has codimension $u^2$. With all degree bounds
at least two, elimination of the smooth equations at the general
point of this locus leaves $u$ equations
with general initial quadrics, and the local length is $2^u$.
If $q$ conditions are available and $u^2\le q<(u+1)^2$,
how much can the remaining conditions add to this length?
A logarithmic estimate cannot distinguish between a negligible
increment and a fixed positive fraction of $2^u$. We bound the
increment itself. In fixed dimension, where corank is bounded,
a different argument gives a limiting slope.

Let $\mathfrak m=(x_1,\ldots,x_n)$ and put
\[
 {\cal P}_{\boldsymbol D}=\prod_{i=1}^n
       \mathbb C[x_1,\ldots,x_n]_{\le D_i,\,0},
 \qquad
 b(F)=\dim_{\mathbb C}\mathbb C[[x]]/(F_1,\ldots,F_n).
\]
The subscript $0$ requires zero constant term. Allow
infinite length. For an irreducible locally closed
subvariety $W$ use its geometric generic length $b(W)$.
Set
\[
 M_{\boldsymbol D}(n,q)=
    \max_{\operatorname{codim}W\le q} b(W).
\]

Here $n\ge1$, and $q$ is a nonnegative integer.
We use the word \emph{cost} for codimension in the ambient
space of tuples with zero constant terms. It is unchanged on
passing from an irreducible locally closed set to its closure.
The geometric generic length agrees with the general length.
Indeed for each integer $a\ge1$ the test $b(F)\ge a$ is the
closed condition
\[
 \dim_{\mathbb C}\mathbb C[[x]]/((F)+\mathfrak m^a)\ge a.
\]
If the truncated length is smaller than $a$, a graded piece
in degree less than $a$ vanishes, so Nakayama gives equality
with the untruncated length. This is the jet criterion of
Binyamini and Novikov \cite[Lemma~1]{BN} with $k=a-1$.
In particular our invariant agrees
with the multiplicity maximum in the polynomial version of
the Gabrielov--Khovanskii problem in
\cite[Section~1.1]{Puk}, with $(n,q)$ in place of $(N,a)$.

\begin{theorem}[Stabilization and fixed dimension]\label{thm:local}
If $D_i\ge q+1$ for every $i$, the maximum is finite and
independent of the degree bounds. Denote it by $M(n,q)$.
For every fixed $n$,
\begin{equation}\label{eq:mainlimit}
 (n-1)!\le
 \lim_{q\to\infty}\frac{M(n,q)}q
 =\sup_{b\in\mathbb Z_{\ge0}}\frac{M(n,b)}{b+1}
 \ \le\ n! .
\end{equation}
The threshold $q+1$ is sharp already for $n=1$.
\end{theorem}

\begin{theorem}[Growing dimension]\label{thm:floor}
Let $q\ge1$, $U=\lfloor\sqrt q\rfloor$, $a=q-U^2$, and $n\ge U$.
Throughout, every degree bound is at least $q+1$. Then
\[
                           M(n,q)=M(U,q).
\]
The following assertions hold uniformly in $n$ for $U\ge U_0$.
One sufficient choice is $U_0=2^{64}$, with no claim of optimality.
Every family of cost at most $q$ and generic length at least
$2^U$ has generic linear corank $U$. Moreover
\begin{equation}\label{eq:floor}
  M(n,U^2+a)=2^U+a\qquad(0\le a\le3).
\end{equation}
For $1\le a\le 2U$ one has
\begin{equation}\label{eq:increment}
 \max\{a,\,2^{\lfloor\sqrt{a-1}\rfloor}\}
       \ \le\ M(n,U^2+a)-2^U
       \ \le\ (a+2)^{32\sqrt a}.
\end{equation}
In particular the least stable cost of length at least $2^m$
is $m^2$ for every $m\ge U_0+1$ and $n\ge m$.
\end{theorem}

The qualification on $U$ in \eqref{eq:floor} is essential.
In any dimension, $n-1$ smooth equations leave a single smooth
parameter. Killing the first $q$ coefficients of the last
equation on that curve costs $q$ and generically gives length
$q+1$. Indeed on a rank chart the pure powers of the free
variable enter independently. Thus $M(n,4)\ge5>2^2$.
The restriction on degrees also matters. For $D_i=2$ and $n\ge2$,
vanishing on a fixed line through zero costs $2n\le n^2$
and gives infinite length.

\begin{corollary}[Failure of the unrounded ratio]\label{cor:ratio}
With $D_i\ge q+1$, for $n\ge\sqrt q$,
\begin{equation}\label{eq:ratio}
  \frac{M(n,q)}{2^{\sqrt q}}
     =2^{-\{\sqrt q\}}+o(1),\qquad
  \frac{M(n,q)}{2^{\lfloor\sqrt q\rfloor}}\longrightarrow1 ,
\end{equation}
where the braces denote fractional part. The set of
subsequential limits of the first ratio, allowing all
integers $q\to\infty$, is $[1/2,1]$. This rules out
the limit in \cite[Conjecture~1.2]{Puk} as stated,
already for $n=q$ and all $D_i=q+1$.
\end{corollary}
\begin{proof}
By \eqref{eq:floor} and \eqref{eq:increment} the difference
$M(n,q)-2^U$ is at most $\exp(O(\sqrt U\log(U+2)))=o(2^U)$.
At $q=m^2$ the first ratio tends to one. At
$q=(m+1)^2-1$ it tends to one half. More generally
$q=m^2+\lfloor 2m\theta\rfloor$ has
$\sqrt q-m\to\theta$ for $0\le\theta\le1$.
\end{proof}

\paragraph{Relation to Pukhlikov's questions.}
Theorem~\ref{thm:local} gives both parts of
\cite[Conjecture~1.1]{Puk}. For growing $n$, the rank
construction of \cite[Example~1.6]{Puk} already gives the
rounded lower bound. The estimates in \cite[Section~4]{Puk}
and \cite{Puk2012} concern the range $q\le n$ and also apply
in low degrees. The denominator in \cite[Conjecture~1.2, p.~33]{Puk}
uses the real square root. Corollary~\ref{cor:ratio} distinguishes
the two normalizations even on the sequence $n=q$.
We make no claim here that the rounded asymptotic extends to
every choice of small degrees. Another extremal problem,
studied by Bihan, Dickenstein and Forsg{\aa}rd \cite{BDF},
bounds local multiplicity in the torus by the cardinality of
the support. Here the budget measures the codimension of a
family in the full coefficient space.

\paragraph{Earlier estimates and stabilization.}
Gabrielov and Khovanskii \cite[Section~5, Theorem~7]{GK}
give a multiplicity estimate for polynomial perturbations of
analytic maps. For a common degree bound $r>q$, take the base
map zero and the parameter $m=q$ in their notation.
Translating the origin to a marked point $x$ identifies the
incidence of translated tuples from a family of cost $c$
with the product of that family and point space. Its codimension
in the space of points and unrestricted coefficients is $n+c$,
including the $n$ values at the marked point. Thus their
estimate already gives a bound independent of $r$ for fixed
$n,q$, of order $O_n((n+q)^{1+1/2+\cdots+1/n})$.

Any such uniform bound implies qualitative degree stabilization
by the jet criterion. Indeed, take a common cutoff at least
$q+1$ and at least the bound rounded up. The image of a family
under truncation has cost at most $q$ and its generic length
is bounded by the cutoff. The tests for that length and the
next one use only the retained coefficients. Conversely a
family at the cutoff lifts with unchanged cost. We give a
direct proof at the explicit cutoff $q+1$, without using the
earlier estimate, and obtain the limiting slope.

\paragraph{Sectional bounds.}
Hickel \cite[Th\'eor\`eme~1.1]{Hic} bounds multiplicity using
the asymptotic Samuel function on general linear sections.
See also Bivi\`a-Ausina and Fukui \cite[Theorem~4.7]{BF}
on mixed \L ojasiewicz exponents. Lemma~\ref{lem:length}
uses the same product principle. Here we bound the sectional
orders by integers obtained from leading directions of jets.
Lemma~\ref{lem:cost} bounds the cost of those directions
simultaneously. We relate its numerical expression to
\cite[Lemma~4, formula~(14)]{GK} in Section~\ref{sec:arcs}.

\paragraph{Proof strategy.}
Sections~\ref{sec:arcs} and~\ref{sec:closure} give two bounds.
The first counts the dimensions of sets of leading vectors of
arcs. The second controls the colength of the integral closure
by testing tangent variations at the Rees valuations.
In Section~\ref{sec:slope} a change of variable of order $k$
multiplies length by $k$ while increasing the cost from $q$
to at most $k(q+1)-1$. It gives the supremum in
\eqref{eq:mainlimit} and extends to systems with more equations
than variables. Sections~\ref{sec:excess}--\ref{sec:lower}
treat growing dimension. We first bound the additional multiplicity
above the quadratic contribution for a single ideal, then show
that a family close to the maximum must spend almost all its
codimension on the linear rank condition.

\section{Leading directions of arcs and the cost of contact}\label{sec:arcs}

Let $W\subset\mathcal P_{\boldsymbol D}$ be irreducible
of codimension $q$. Write $F$ for its geometric generic tuple
over an algebraically closed field $K$ containing the function
field of $W$. From now on lengths and dimensions of local
algebras are taken over the current coefficient field. We
write $\ell$ for length, $\overline I$ for the integral closure
of an ideal $I$, and $J_F$ for the Jacobian matrix. Take
$1\le D\le\min_i D_i$.
For $1\le j\le D$ and $m\ge1$ consider jets
\begin{equation}\label{eq:arc}
 x(t)=t^m(v+v_1t+\cdots+v_{(j-1)m}t^{(j-1)m}),\quad
 v\ne0,\qquad F(x(t))=0\bmod t^{jm+1}.
\end{equation}
Denote by $h_{j,m}$ the dimension of the closure of the
image in the $v$-space, with value zero for the empty
image. This is an affine cone dimension by rescaling $t$.
Use
\[
                  h_j=\max_{m\ge1}h_{j,m}.
\]
Each value being maximized lies between $0$ and $n$.
We take no closure of a countable union. Truncation
shows $h_1\ge\cdots\ge h_D$ and $h_1$ is the corank of
the linear part.

\begin{lemma}[Independent conditions at successive orders]
\label{lem:cost}
At the geometric generic point one has
\begin{equation}\label{eq:cost}
        \boxed{\displaystyle
        \sum_{j=1}^D h_j\binom{h_j+j-1}j\le q .}
\end{equation}
\end{lemma}
\begin{proof}
Filter the tangent space of the full coefficient space
by order of vanishing of a variation $G$. Write $L_j$
for the image in order $j$ of tangent vectors to $W$
of order at least $j$. This is a subspace of the space
of $n$-tuples of degree $j$ homogeneous forms. The sum
of its codimensions over $j\le D$ is at most $q$, by the
associated graded of the inclusion of tangent spaces.

Fix $j$ with $h=h_j>0$ and $m$ attaining it. Choose a
component of the incidence \eqref{eq:arc} over $W$
dominating $W$ and giving an image of dimension $h$
in the geometric generic fibre. We may pass to a finite
extension to separate geometric components. At a general
point of this component every tangent vector to $W$
lifts. In the fibre, the differential of projection to
$v$ has rank $h$. Indeed take reduced structures and
use generic smoothness for the maps to $W$ and to the
closure of the leading-vector image in the fibre.
Both assertions hold on a dense open in the chosen
component over the generic point.

Set $a=(j-1)m$, $A=K[t]/(t^{a+1})$ and
$J=(\partial F_i/\partial x_b)(x(t))$ over $A$.
For any lifting of $G$ with order at least $j$,
write the variation of the arc as $t^m u(t)$.
Differentiation and division by $t^m$ give
\[
                       Ju=-t^aG_j(v)\quad\text{in }A^n .
\]
In particular $\ker J$ contains $h$ vectors independent
modulo $t$, from the tangent vectors in the fibre.
They extend to a basis of $A^n$. Thus $\operatorname{im}J$
is generated by at most $n-h$ vectors. Diagonal reduction
over the principal ideal ring $A$ gives
\[
       \dim_K(\operatorname{im}J\cap t^a K^n)\le n-h,
\]
since a nonzero diagonal ideal contributes one dimension
to the intersection. This includes $a=0$. The value of
every element of $L_j$ at this $v$ must therefore belong
to a space of codimension at least $h$.

On an irreducible affine cone of dimension $h$ at least
$\binom{h+j-1}j$ scalar forms of degree $j$ restrict
independently, by linear Noether normalization. Take that
many leading vectors with independent evaluation maps
in the dense image where the differential calculation
applies. Such vectors can be chosen successively because
a nonzero restricted form cannot vanish on a dense subset.
The simultaneous evaluation of arbitrary tuples is
surjective. The same $L_j$ is constrained at all these
vectors, even though the subspaces of allowed values may
differ. This proves the required lower bound on its
codimension and summing gives \eqref{eq:cost}.
\end{proof}

\begin{lemma}[From directions to length]\label{lem:length}
If $h_D=0$, the zero is isolated and
\begin{equation}\label{eq:product}
 b(F)\le\prod_{a=1}^n d_a
       =\prod_{j=1}^{D-1}\left(1+\frac1j\right)^{h_j},
 \qquad d_a=\min\{j\mid h_j<a\}.
\end{equation}
All lifts of the $D$-jet have the same length.
\end{lemma}
\begin{proof}
A positive dimensional zero germ contains a formal curve
through zero, contradicting $h_D=0$. In fact every
nonconstant arc $\gamma$ through zero satisfies
\begin{equation}\label{eq:arcineq}
        \operatorname{ord}F(\gamma)\le
            D\operatorname{ord}\gamma ,
\end{equation}
where order of a vector means minimum order. Elements of
$\mathfrak m^{D+1}$ have strictly larger order than the
left side. Two lifts therefore generate ideals with equal
integral closures by the valuation criterion. Indeed for
primary ideals it suffices to test the divisorial
valuations on the normalized blowups over the closed
point. Completing at such a divisor gives a power series
parameter over an extension of the ground field, and
\eqref{eq:arc} has no solutions there either for $j=D$.
Thus the two multiplicities coincide and equal the
respective lengths since both ideals are parameter ideals
in a regular ring. For the integral closure facts here and
below see \cite[Chapters~6, 10 and 11]{SH}.

Choose a very general linear flag $V_i$ of vector
dimensions $0,\ldots,n$. With $a=n-i+1$ the space
$V_i$ meets none of the projectivized leading cones
at order $d_a$. Each has projective dimension at most
$a-2$, and only countably many $m$ occur. We can work
over an uncountable algebraically closed extension.
Consequently on arcs in $V_i$ the constant in
\eqref{eq:arcineq} can be replaced by $d_a$.

Take general constant linear combinations $g_1,\ldots,g_n$
of the $F_b$. Write $e_i$ for the length on $V_i$ cut
out by $g_1,\ldots,g_i$, and $e_0=1$. On $V_i$ the first
$i-1$ combinations cut out a Cohen--Macaulay curve.
Indeed on each slice the full system has isolated zero,
so successive general combinations cut dimension down
by one. On this curve compare intersection with $g_i$
and with the linear form on $V_i$ cutting $V_{i-1}$.
On each normalized reduced branch the respective orders
are $\operatorname{ord} F(\gamma)$ and
$\operatorname{ord}\gamma$. For each $i$ one may first
choose $V_i$ and the first $i-1$ combinations, then
the hyperplane and $g_i$, avoiding cancellations on
finitely many branches. This holds simultaneously by
taking a geometric generic flag and combination matrix.

The two lengths are the corresponding sums of orders
with the same generic branch multiplicities by
associativity of multiplicity and normalization of
a reduced curve. Thus $e_i\le d_{n-i+1}e_{i-1}$.
Multiply and use $d_a=1+\#\{j\mid h_j\ge a\}$ to telescope.
\end{proof}

\paragraph{Comparison of the counts.}
Suppose $h_D=0$. Put $h_0=n$. The left side of
\eqref{eq:cost}, with the cost of the constant terms restored,
satisfies
\[
 n+\sum_{j=1}^D h_j\binom{h_j+j-1}{j}
       =\sum_{a=1}^n d_a\binom{d_a+a-2}{a-1}.
\]
Indeed set $f_j(a)=a\binom{a+j-1}j$ for $a>0$, $f_j(0)=0$.
Expand $f_j(h_j)$ by differences in $a$ and use
$h_j\ge a$ exactly for $0\le j<d_a$. Summing
$f_j(a)-f_j(a-1)$ over this interval gives
$a\binom{a+d_a-1}a-(a-1)\binom{a+d_a-2}{a-1}$,
the indicated summand. For $\nu_i=d_{n-i+1}$ the right
side is exactly the expression in \cite[formula~(14)]{GK},
and $\prod_i\nu_i=\prod_a d_a$. This comparison concerns the
numerical expressions. The orders in \cite[Definition~4]{GK}
use successive zero sets, whereas the $h_j$ here use jets
of the entire tuple and also control arbitrary lifts.

\begin{corollary}[A common truncation]\label{cor:stab}
If $\min D_i\ge q+1$, projection to order $q+1$ preserves
the geometric generic length of every irreducible family
of codimension at most $q$, on taking its image closure.
Conversely the inverse image of every such family of
jets has the same codimension and generic length.
\end{corollary}
\begin{proof}
Take $D=q+1$. The image closure has codimension at most
$q$, since the projection is a vector space quotient.
If its $h_D$ were positive, every one of the $D$ summands
of \eqref{eq:cost} would be at least one. Apply
Lemma~\ref{lem:length} on that closure. Inverse images
are products with an affine space.
\end{proof}

Thus every generic length realizable at the specified
codimension or less can be read in the same jet space.
The threshold is sharp uniformly in $n$. For $n=1$ all
coefficients through order $q$ can vanish at cost $q$.

\section{Tangent variations and integral closure}\label{sec:closure}

The next estimate uses one target subspace for finitely many
valuations. We include the case of $n+s$ equations in $n$
variables. For $s>0$ our invariant is the Hilbert--Samuel
multiplicity $e(I)$, which can differ from $\ell(R/I)$.
When $s=0$ it equals $b(F)$ at an isolated zero.

\begin{proposition}[Colength of the integral closure]\label{prop:closure}
Let $F$ be the geometric generic tuple of an irreducible family
of $n+s$ vanishing polynomials in $n$ variables, of codimension
at most $q$ in the full space for the given degree bounds.
Assume $s\ge0$, $\min_i D_i\ge D=\lfloor q/(s+1)\rfloor+1$
and $I=(F)$ primary at the origin. Put
$R=K[[x_1,\ldots,x_n]]$ and let $n-u$ be the linear rank. Then
\begin{equation}\label{eq:closure}
 \ell(R/\overline I)
 \le 1+u+\left\lfloor\frac{q-u(u+s)}{s+1}\right\rfloor
 \le D,\qquad
 e(I)\le u!\,\ell(R/\overline I).
\end{equation}
For square systems the first bound is $1+u+q-u^2$
and isolation follows from Corollary~\ref{cor:stab}.
\end{proposition}
\begin{proof}
Take $K$ to be the algebraic closure of the function field
of the family. Use the finitely many Rees valuations of $I$
to test membership in $\overline I$
\cite[Theorem~10.2.2]{SH}. They are centred at the closed
point since $I$ is primary there. At one such valuation write
the completed valuation ring as $L[[t]]$ with a coefficient
field containing $K$. Indeed lift a transcendence basis of the
residue field over $K$, then lift the separable algebraic
extension by Hensel's lemma. The images of the variables
form an arc $x(t)$. Put
\[
   m=\operatorname{ord}_t x(t),\qquad
   d=\operatorname{ord}_t F(x(t)),\qquad a=d-m\ge0.
\]

Suppose $a>0$. Work over $A=L[[t]]/(t^a)$ and write
$J=J_F(x(t))$ over $A$. Differentiating with respect to $t$
gives
\[
       J\big(t^{1-m}x'(t)\big)=0\quad\text{in } A^{n+s}.
\]
The vector in parentheses is nonzero modulo $t$ in
characteristic zero. It extends to a basis of $A^n$.
Thus $\operatorname{im}J$ has at most $n-1$ generators and,
as in Lemma~\ref{lem:cost}, the subspace
\[
 S=\{w\in L^{n+s}:t^{a-1}w\in\operatorname{im}J\}
\]
has dimension at most $n-1$. Choose one $(s+1)$-plane
$V\subset\mathbb C^{n+s}$ such that $V_L\cap S=0$ for
every valuation with $a>0$. For each valuation this requires
a suitable maximal minor of a basis matrix for $S$ augmented
by $s+1$ variable columns to be nonzero. Express its finitely
many coefficients in a basis of their complex span. At least
one resulting complex polynomial is nonzero. Avoid its zero
set for each valuation and choose the columns independent.

Let $G$ be a tangent variation of $F$ with values in $V_K$,
of orders $2$ through $D$. A tangent vector at the generic
point gives a $\mathbb C$-derivation $\partial$ of the function
field into $K$ carrying the coefficients of $F$ to those of $G$.
Extend it to $K$ and then to $L$ by a transcendence basis and
separability. Act coefficientwise on $L[[t]]$, fixing $t$.
This operation does not decrease order. The chain rule gives
\begin{equation}\label{eq:tangent}
 t^{-m}G(x(t))\equiv
       -J\big(t^{-m}\partial x(t)\big)\pmod {t^a},
\end{equation}
since $\partial(F(x(t)))$ has order at least $d$. If
$h=\operatorname{ord}_t G(x(t))<d$, then $h\ge2m$ and $a>0$.
Multiplication in \eqref{eq:tangent} by $t^{d-1-h}$ puts the
nonzero leading coefficient of $G(x(t))$ in $V_L\cap S$,
a contradiction. Thus every component of $G$ belongs to
$\overline I$.

The rank condition costs $u(u+s)$. Its determinantal locus
is smooth at the given rank, contains the family and admits
every variation of order at least two in its tangent space.
Hence on restricting to $V_K$-valued variations of orders
$2$ through $D$ at most $q-u(u+s)$ linear conditions remain.
In a basis of $V$ each of the $s+1$ scalar coordinates must
belong to $\overline I$. With
$T=\ell(R/(\overline I+\mathfrak m^{D+1}))$, this gives
\[
              (s+1)(T-1-u)\le q-u(u+s).
\]
Indeed the image of $\overline I$ in degree one has rank
$n-u$. To see this, eliminate $n-u$ smooth rows. The image
of $\overline I$ in the quotient is integral over an ideal
of order at least two and hence has order at least two.
The scalar polynomials of orders $2$ through $D$ therefore
span a space of dimension $T-1-u$ in the truncated quotient.
Now $T\le 1+\lfloor(q-u(u-1))/(s+1)\rfloor\le D$.
Some graded piece in degrees $0$ through $D$ must vanish.
Nakayama gives the same bound for the full colength.

Write $R=R'[[w_1,\ldots,w_{n-u}]]$ with the smooth rows as
$w_i$. Then $I=(w)+I'R$, where $I'$ is the image in the
regular quotient $R'$ of dimension $u$. By comparing
coefficients of the monomials in $w$ in each power of $I$,
\[
   \operatorname{gr}_I R
       \simeq(\operatorname{gr}_{I'}R')[W_1,\ldots,W_{n-u}],
       \qquad e(I)=e(I').
\]
The multiplicity equality follows from the Hilbert series.
Since $\overline{I'}$ contains the image of $\overline I$,
\[
  e(I)=e(\overline{I'})
       \le u!\,\ell(R'/\overline{I'})
       \le u!\,\ell(R/\overline I).
\]
Here the inequality is Lech's bound \cite{Lech} in a regular local
ring. To see it directly for a primary ideal $B$ in a
power series ring, take lowest monomials in a degree
order. If its initial ideal is $C$, then
$\operatorname{in}(B^l)\supset C^l$. A monomial outside
$C^l$ has exponent vector whose coordinatewise quotient
by $l$, rounded down, lies outside $C$. Counting gives
$\ell(R'/B^l)\le l^u\ell(R'/B)$ and taking leading
coefficients proves the inequality. For $u=0$ the
length is one.
\end{proof}

\subsection{Bounds that hold in all dimensions}

These estimates give a first bound on the corank. All logarithms without a subscript are natural.
\begin{proposition}\label{prop:localbound}
For the stable maximum,
\begin{equation}\label{eq:local}
 2^{\min(n,\lfloor\sqrt q\rfloor)}\le M(n,q)
 \le \min\left\{ n!(q+1),\
       2^{\sqrt q+O(q^{1/4})}\right\},
\end{equation}
with an absolute implied constant. For fixed $p\ge2$, if
\begin{equation}\label{eq:interval}
 n\left(\binom{n+p-1}{p-1}-1\right)\le q=o(n^{p+1})
 \quad\text{as }n\to\infty,
\end{equation}
then $M(n,q)^{1/n}\to p$.
\end{proposition}
\begin{proof}
For fixed $p\ge2$ and $u=h_1$ we record the inequality
\begin{equation}\label{eq:log}
 \begin{aligned}
 \log b(F)
 &\le\sum_{j=1}^{p-1} h_j\log(1+1/j)
                      +O_p(q^{1/(p+1)})\\
 &\le u\log p+O_p(q^{1/(p+1)}).
 \end{aligned}
\end{equation}
We evaluate all the $h_j$ at a geometric generic point of a
family of cost at most $q$. Here and below set $h_j=0$ beyond the common truncation
$D=q+1$. Indeed \eqref{eq:cost} gives
$h_j\le(j!q)^{1/(j+1)}$. In the logarithm of
\eqref{eq:product} keep the term at $p$ separately
and bound the tail by $h_{p+1}\log(q+1)$. These are
together $O_p(q^{1/(p+1)})$.

Stabilization follows from Corollary~\ref{cor:stab}.
The upper bounds follow from Proposition~\ref{prop:closure}
and a refinement of \eqref{eq:log}. For $p=2$
the cost already spent in degree one is $u^2$, so
there are at most $q-u^2$ further positive terms. Applying
that tail estimate with $q-u^2$ in place of $q$ gives
\begin{equation}\label{eq:refine}
 \log_2 b(F)\le u+O((q-u^2)^{1/3})
                   \le \sqrt q+O(q^{1/4}).
\end{equation}
Indeed with $z=\sqrt q-u\ge0$ the improvement over
$\sqrt q$ is at most $-z+C q^{1/6}z^{1/3}$ for an
absolute $C$. Maximizing gives the assertion.
These bounds also ensure a finite maximum. Prescribe linear corank
$u=\min(n,\lfloor\sqrt q\rfloor)$ at cost $u^2$.
Eliminating the smooth equations leaves $u$ equations
with general initial quadrics, of length $2^u$.
For $q=0$ simply use full rank. More generally, when
$p\ge2$, imposing order at least $p$ on every equation
costs exactly
\[
                    C(n,p)=n\left(\binom{n+p-1}{p-1}-1\right).
\]
If $C(n,p)\le q$ then $p\le q+1$. The initial forms
of degree $p$ of a general such tuple form a regular
sequence. Its associated graded quotient is the
homogeneous complete intersection, of length $p^n$.
This and \eqref{eq:log} give the claimed limit under \eqref{eq:interval}.
\end{proof}
In particular, $\log_2 M(n,q)/\sqrt q\to1$ uniformly when
$n\ge\sqrt q$. We next prove the fixed-dimensional assertion
before turning to the multiplicative estimate in Corollary~\ref{cor:ratio}.

\section{Fixed dimension and ramified substitutions}\label{sec:slope}

\subsection{Allowing extra equations}
For integers $s\ge0$ we now allow $n+s$ polynomials in $n$
variables, still vanishing at the origin. The invariant of an
$\mathfrak m$-primary ideal $I$ is its Hilbert--Samuel
multiplicity $e(I)$, with value infinity for a nonisolated
zero. A general choice of $n$ linear combinations of the
generators is a reduction of $I$, so its length is $e(I)$
by \cite[Chapter~8]{SH}. This need not be the length
cut out by all $n+s$ equations when $s>0$. For a tuple $F$
its multiplicity is the minimum of $b(AF)$ over constant
$n$ by $(n+s)$ matrices $A$, by monotonicity and reduction.
Indeed, the nonempty open set of reductions over a geometric
generic field meets the constant matrices by Zariski density.
The condition $e((F))\ge l$ is the intersection of the closed
conditions $b(AF)\ge l$. Thus a finite generic multiplicity is
constant on a dense open set.

\begin{proposition}\label{thm:excess}
The maximum generic multiplicity at cost at most $q$ stabilizes
as soon as every degree bound is at least
$\lfloor q/(s+1)\rfloor+1$. Its stable value $M_s(n,q)$
satisfies
\begin{equation}\label{eq:rectlech}
  M_s(n,q)\le n!\left(1+\frac{q}{s+1}\right).
\end{equation}
In particular $M_0(n,q)=M(n,q)$.
\end{proposition}
\begin{proof}
With the same definition of leading vectors, the
Jacobian in Lemma~\ref{lem:cost} now has $n+s$
rows. Its image still has at most $n-h_j$ generators.
The socle test thus imposes at least $s+h_j$ conditions
per vector. The two inequalities become
\begin{equation}\label{eq:rectcost}
 \sum_{j=1}^D(s+h_j)\binom{h_j+j-1}j\le q,\qquad
 e(I)\le\prod_{j=1}^{D-1}(1+1/j)^{h_j},
 \qquad D=\lfloor q/(s+1)\rfloor+1.
\end{equation}
Indeed $h_D=0$ since each positive term costs at
least $s+1$. In the flag proof use $n$ general
combinations of the full system. On a branch of each
intermediate curve the next combination has order
equal to the minimum over the full system. This gives
the product bound for $e(I)$. The argument with
integral closures proves stabilization exactly as in
Corollary~\ref{cor:stab}.

This proves isolation for every geometric generic tuple under
consideration. Proposition~\ref{prop:closure} applies at the
stated degree threshold, without changing rows or raising any
degree bound. In particular, with $n-u$ the generic linear rank,
\[
 e(I)\le u!\left(1+
             \left\lfloor\frac{q-u(u-1)}{s+1}\right\rfloor\right)
       \le n!\left(1+\frac{q}{s+1}\right).
\]
This proves \eqref{eq:rectlech}.
\end{proof}

\subsection{The fixed-dimensional limit}
Write $p$ for the number of extra equations in this subsection.
We keep $n$ in the notation since $q$ can be arbitrarily large
compared with $n^2$.

\begin{theorem}[Fixed-dimensional limit]\label{thm:slope}
For every $n\ge1$, $p\ge0$, $q\ge0$ and $k\ge1$
one has
\begin{equation}\label{eq:amplify}
 \boxed{\ M_p(n,k(q+p+1)-(p+1))\ge k M_p(n,q).\ }
\end{equation}
Consequently
\begin{equation}\label{eq:capacity}
 \boxed{\ \lambda_{n,p}:=\lim_{q\to\infty}\frac{M_p(n,q)}q
       =\sup_{b\ge0}\frac{M_p(n,b)}{b+p+1}.\ }
\end{equation}
The supremum is over integers. In particular
\begin{equation}\label{eq:bracket}
    \frac{n!}{n+p}\le\lambda_{n,p}\le\frac{n!}{p+1}.
\end{equation}
For square systems the denominator in the supremum
is $b+1$ and the bounds are $(n-1)!$ and $n!$.
\end{theorem}

The substitution behind \eqref{eq:amplify} has
two parts. A varying zero of constant length gives
a finite free algebra on a formal disc. Intersecting
it with a graph of order $k$ multiplies the length
by $k$. At a constant family, the independent
coefficient variations on that disc occupy distinct
residue classes modulo $k$ in the new variable.
Allowing the zero to move along a hyperplane gives
the shift $p+1$.

\begin{lemma}[Length on a graph]\label{lem:graph}
Write the variables as $(x,z)$ with $n-1$ entries
of $x$. Let $F_s(x,z)$ be $n$ equations over
$K[[s]]$ with zero constants in $(x,z)$, of
length $e$ at the origin on the special and
geometric generic fibres, in the respective
completed local rings. For any
$h(s)\in s K[[s]]^{n-1}$, the tuple
\[
                      F_y(x-h(y),y^k)
\]
has length $ke$ in $K[[x,y]]$.
\end{lemma}
\begin{proof}
Let $B=K[[s,x,z]]/(F_s)$. It is finite over
$K[[s]]$ by completeness, since $B/sB$ is finite
dimensional. More explicitly, lifts of a basis
generate by successive approximation in $s$.
The $s$-adic and maximal ideal topologies agree
because $B/sB$ is Artinian. The equations together
with $s$ form a system of parameters in a regular
ring, so $B$ is free of rank $e$ over $K[[s]]$.
The quotient of $B$ by $(x,z)^e$ has generic rank
$e$ by the length hypothesis on the completed
generic fibre. Indeed this truncated quotient is
computed by the same finite matrices before and
after passing to $K((s))$. The kernel of this quotient has rank zero
and lies in a free module, so it is zero. Thus $(x,z)^e B=0$.
This step excludes any part of the finite algebra
moving away from the origin on the generic fibre.

Multiplication by $z$ on $B$ is nilpotent. Hence
the determinant of $s^k-z$ is $s^{ke}$ and its
cokernel has length $ke$ by elementary divisors
over the discrete valuation ring. Taking this
quotient substitutes $z=s^k$. Translation of $x$
by $-h(s)$ is an automorphism preserving the
origin. Renaming $s$ proves the assertion.
\end{proof}

The equal-length hypothesis is necessary. In one variable take
$F_s(z)=z(z-s)$. Its local lengths at zero on the special and
generic fibres are two and one, respectively. For $k\ge2$,
$F_y(y^k)=y^k(y^k-y)$ has order $k+1$ instead of $2k$.
The second zero has left the origin on the generic fibre.

\begin{lemma}[Infinitesimal translations]\label{lem:translate}
Let $W$ be a family of vanishing polynomial tuples
of fixed degree bound with isolated generic zero.
At its geometric generic tuple $F$, no nonzero
constant source translation $D_bF$ is tangent
to $W$. Here $D_b$ is directional differentiation
in the source and the assertion includes directions
over the geometric generic field.
\end{lemma}
\begin{proof}
If $D_bF$ is tangent, some coefficient derivation $\partial$
satisfies $\partial F=D_bF$, as in the proof of
Proposition~\ref{prop:closure}. Hence $\partial-D_b$ preserves
$(F)$ and induces a derivation of the Artinian quotient.
For each variable take the least $r\ge1$ with $x_i^r=0$ there.
Applying this derivation gives $-r b_i x_i^{r-1}=0$.
Since the characteristic is zero and $x_i^{r-1}\ne0$,
we have $b_i=0$ for each $i$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:amplify}]
Put $e=M_p(n,q)$, $m=n+p$ and choose a common
degree bound $D\ge ke+1$ as large as needed for
stabilization at the initial cost. In that space
take an irreducible family $W$ of cost $c\le q$
with generic multiplicity $e$. Pass to its smooth
open set with that multiplicity. Put
$N=\dim K[x,z]_{\le D}$, including the constant.
Thus $\dim W=m(N-1)-c$.

Use arcs $F_s$ on this open set. The first $k$
coefficients, through $s^{k-1}$, have
$k\dim W$ parameters. For clarity choose an
\'etale coordinate chart on the smooth set.
In these coordinates allow arbitrary terms of
orders $1,\ldots,k-1$ and put higher terms zero.
Lift back uniquely from the chosen point by formal
\'etaleness. Every finite truncation is algebraic
in these parameters on a chart, and constant arcs
are included. Also choose $h(s)$ with $n-1$ entries
and free coefficients in orders $1,\ldots,k-1$.
Use the output of Lemma~\ref{lem:graph}, now
with all $m$ rows, in the finite ring
\[
                 K[[x,y]]/(x_1,\ldots,x_{n-1},y^k)^{D+1}.
\]
Each surviving monomial has a unique expression $y^j x^\alpha
(y^k)^b$ with $0\le j<k$ and $|\alpha|+b\le D$.
Thus the ring has dimension $kN$. This truncation
uses a longer arc than order $k-1$ in general.
The chosen lift specifies all required coefficients. In
particular, terms involving $h(y)$ are substituted before
taking the indicated quotient.

Let $L$ be the field of the arc and translation parameters.
Take an $n$ by $m$ matrix $A$ of independent indeterminates
over $L$, held constant in $s$. They remain algebraically
independent over $L((s))$ inside $L(A)((s))$, by comparison
of coefficients. Thus $AF_s$ gives a general reduction on
both the special and the generic fibre, of length $e$ in
each case. Apply Lemma~\ref{lem:graph} over $L(A)$.
The resulting square tuple has length $ke$. Since the full
output tuple before taking combinations is defined over $L$,
the same $A$ gives a general reduction of that tuple as well.
Consequently the output multiplicity is $ke$. Every lift
of this generic output to sufficiently long ordinary jets
has the same multiplicity.
Indeed the omitted ideal lies in the ordinary
$(D+1)$st power of the maximal ideal, and the
length test for $ke$ and $ke+1$ on general
combinations is already determined there.

It remains to bound the cost of the output.
At a general constant arc with $h=0$, the
differential of our chosen lifting in \'etale
coordinates is constant in $s$ on the tangent
coefficients, since the derivative of the
inverse chart is evaluated at that constant arc.
Explicitly the output variations are
\begin{equation}\label{eq:residues}
 \sum_{j=0}^{k-1} y^j
                \big(G_j-D_{(b_j,0)}F\big)(x,y^k),
 \qquad G_j\in T_FW,\quad b_j\in K^{n-1},\quad b_0=0 .
\end{equation}
All $G_j$ vary independently. The residue classes
separate the summands, and the coefficient polynomials
of degree at most $D$ survive intact. Within each
summand Lemma~\ref{lem:translate} gives injectivity.
Thus the image dimension is at least
$k\dim W+(k-1)(n-1)$. In the vanishing output
space the cost is at most
\[
 m(kN-1)-k\big(m(N-1)-c\big)-(k-1)(n-1)
                 =kc+(k-1)(p+1).
\]
Ordinary jets of sufficiently high order project
onto the finite ring used above. Pull back by this
projection and use stabilization. This proves
\eqref{eq:amplify}.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:slope} and~\ref{thm:local}]
Let $S$ be the supremum in \eqref{eq:capacity}.
It is finite and at most $n!/(p+1)$ by
\eqref{eq:rectlech}. For fixed $b$ and large $q$, put
$k=\lfloor(q+p+1)/(b+p+1)\rfloor$. The stable maximum is
nondecreasing in the cost, as one can compare any two costs
at common sufficiently high degrees. Thus \eqref{eq:amplify}
gives
\[
     \liminf_{q\to\infty}\frac{M_p(n,q)}q
                      \ge\frac{M_p(n,b)}{b+p+1}.
\]
Take the supremum over $b$. The upper limit is at most $S$
since $M_p(n,q)\le S(q+p+1)$. For the lower bound on $S$,
require order at least $d$ in all rows, at cost
$(n+p)(\binom{n+d-1}{n}-1)$. A general reduction has initial
forms of degree $d$ forming a regular sequence, giving
multiplicity $d^n$. Letting $d\to\infty$ proves
\eqref{eq:bracket}. Taking $p=0$ proves
\eqref{eq:mainlimit}. Stabilization and sharpness in one
variable follow from Corollary~\ref{cor:stab} and the
example following it.
\end{proof}

For example $M_p(1,q)=1+\lfloor q/(p+1)\rfloor$,
since all rows must vanish to the desired order.
In any fixed dimension, \eqref{eq:bracket} implies
$p\lambda_{n,p}\to n!$ as $p\to\infty$.
In the square case \eqref{eq:mainlimit} shows that computing
whether the slope is $(n-1)!$ amounts to deciding the
inequalities $M(n,q)\le (n-1)!(q+1)$ at every finite cost.

\section{An additive bound for a single ideal}\label{sec:excess}

We return to square systems. On eliminating the smooth equations
at a point of linear corank $u$, the remaining ideal lies in
$\mathfrak m^2$ in $u$ variables. Its multiplicity is at
least $2^u$. The aim of this section is to control how much
can be added to $2^u$ when the space of quadrics in its integral
closure has small codimension. The estimate must allow a
positive-dimensional or nonreduced base scheme on the exceptional
divisor.

\subsection{A coefficient calculation in positive characteristic}
\label{sec:cartier}

The purpose of reduction to positive characteristic
is to count high powers of an ideal using polynomials
of bounded degree. We give the required change of
coordinates for the top-degree Cartier operator
directly. For background on Cartier see
\cite[Section~9]{EV}.

\begin{lemma}[Extraction in polynomial coordinates]\label{lem:cartier}
Let $L$ be an algebraically closed field of prime
characteristic $p$. In $L[y_1,\ldots,y_u]$ take
$\xi_1,\ldots,\xi_u$ of degrees at most $D\ge1$ such that
$\Delta=\det(\partial \xi_i/\partial y_j)\ne0$.
If $\deg f\le 2Dp$ then
\begin{equation}\label{eq:cartier}
     \Delta^p f=\sum_{0\le\alpha_i<p}
          \xi^\alpha B_\alpha(y)^p,\qquad
                  \deg B_\alpha\le (2u+2)D .
\end{equation}
\end{lemma}
\begin{proof}
Write $\rho=(p-1,\ldots,p-1)$. Define $C$ to retain
only monomials $y^{p\gamma+\rho}$, replace them by
$y^\gamma$ and take $p$th roots of coefficients.
Then $C(g^p h)=g C(h)$ and $C$ kills partial derivatives.
It extends to rational functions by clearing $p$th
power denominators. We claim for $0\le\alpha_i,\beta_i<p$
that
\[
          C(\Delta\,\xi^{\rho-\alpha+\beta})
                    ={\bf1}_{\alpha=\beta}\Delta .
\]
If $\alpha\ne\beta$, some exponent plus one is
invertible in $L$. The top form given by this
monomial in $\xi$ times $d\xi_1\wedge\cdots\wedge d\xi_u$
is exact, by integrating in that variable. Its coefficient
in the $y$ coordinates is a sum of partial derivatives.

For equality of the indices it suffices to show
$C(\Delta\,\xi^\rho)(a)^p=\Delta(a)^p$ at each $a$.
For any polynomial $h$, $C(h)(a)^p$ is the coefficient
of $z^\rho$ in $h(a+z)$, by expanding in the basis
$y^\alpha$ over the $p$th powers. We can replace
$\xi_i$ by $\xi_i-\xi_i(a)$ here, since the lower
terms are killed by the preceding exact-form argument.
Only the linear parts of $\xi_i(a+z)-\xi_i(a)$ and
the constant part of $\Delta(a+z)$ can now contribute.
On the top degree of $L[z]/(z_1^p,\ldots,z_u^p)$ a
linear change with matrix $A$ acts by $\det(A)^{p-1}$.
This follows for diagonal matrices, permutations and
elementary additions directly, hence for every matrix
by density. This proves the claim.

The $p^u$ monomials $\xi^\beta$ are independent over
$L(y)^p$ by the claim, hence are a basis as the field
degree is $p^u$. Write $f=\sum_\beta \xi^\beta c_\beta^p$ in
the rational function field. The claim gives
$B_\alpha=C(\Delta\,\xi^{\rho-\alpha}f)=\Delta c_\alpha$.
These are polynomials by the definition of $C$, so multiplying
the expansion by $\Delta^p$ gives \eqref{eq:cartier}.
The degree before extraction is at most
$u(D-1)+u(p-1)D+2Dp$, giving the bound.
\end{proof}

The crucial feature of \eqref{eq:cartier} is that
after localization at $\Delta$ some of the $\xi_i$
may themselves be equations of the ideal. Their
exponents will be counted by a simplex, while the
other exponents range over a cube. A cube in all
$u$ variables would lose a factorial.

\subsection{Bounding the excess over the quadratic contribution}

Let $R=K[[x_1,\ldots,x_u]]$ with $K$ algebraically
closed of characteristic zero, and let $\mathfrak m$
be its maximal ideal. For an ideal $J\subset\mathfrak m^2$
write $W(J)$ for its image in
$\mathfrak m^2/\mathfrak m^3$, a vector space of
quadrics. The rank at a common projective zero means
the rank of their differentials in an affine chart
of $\mathbb P^{u-1}$.

\begin{proposition}[A bound from the quadratic system]
\label{prop:blow}
Let $I$ be a primary parameter ideal at the origin and
suppose
\[
 I\subseteq J\subseteq\overline I\subseteq\mathfrak m^2,
 \qquad \mathfrak m^D\subseteq J,\qquad D\ge3 .
\]
Suppose $W=W(J)$ has codimension at most $Q$ among
quadrics and has rank at least $u-b$ at every common
projective zero, where $1\le b\le u$. Set
\[
      h=1+\lceil\sqrt{2Q}\rceil,\quad B=(2u+2)D,\quad
      A=(u+B+2)^{2h+2}.
\]
Then
\begin{equation}\label{eq:blow}
 0\le \ell(R/I)-2^u
       \le u\binom ub^2\, A\,\frac{u!}{(u-b)!}\,D^b .
\end{equation}
If the quadrics have no common projective zero the
left-hand difference is zero.
\end{proposition}
\begin{proof}
The lower bound follows by monotonicity of multiplicity,
since $e(\mathfrak m^2)=2^u$.
We give details of specialization, the count on the
blowup and the passage back to the leading coefficient.

\smallskip
\noindent\emph{Finite data.}
We can work with polynomial generators at the origin.
Indeed if $\mathfrak m^l\subset I$, truncating generators
of $I$ through degree $l$ does not change $I$ by
Nakayama. Use $u$ generators for $I$. Use generators
through degree $D$ for $J$, including the monomials
of degree $D$. All relevant hypotheses persist over
algebraic closures of finite fields of arbitrarily
large characteristic, with the same length $e=\ell(R/I)$.
Here are explicit reasons. The inclusion of
$\mathfrak m^l$ in $I$ can be checked modulo
$\mathfrak m^{l+1}$ by Nakayama, and length is then a
finite matrix rank test. The inclusion $I\subseteq J$
is also finite. For integrality take an integer $v$
with $J^{v+1}=I J^v$, which exists since $I$ is a
reduction of $J$. This equality can be tested modulo
$\mathfrak m^{l+Dv+1}$ since $I J^v$ contains
$\mathfrak m^{l+Dv}$. The condition on the quadratic
dimension is a rank test. Failure of the pointwise
rank bound is detected by a closed incidence on
projective space. Spread the finitely many coefficients
and successful tests over a finitely generated
$\mathbb Z$-algebra inside $K$ and shrink its spectrum
accordingly. Its image contains a nonempty open of
$\operatorname{Spec}\mathbb Z$, giving the required
specializations.

\smallskip
\noindent\emph{What must be counted.}
Work over such an algebraically closed field $L$ of
characteristic $p$, using the same letters for the
specialized ideals in $L[[x]]$. Put $M=\lfloor p/D\rfloor$
and take $p$ large enough that $M>u+1$. We will bound
$\ell(R/\overline{J^M})$. We have
\begin{equation}\label{eq:lowerpower}
 e\binom{M-2}{u}=\ell(R/I^{M-u-1})
                   \le\ell(R/\overline{J^M}).
\end{equation}
For clarity, $\overline{J^M}=\overline{I^M}$ by
reduction. The containment used in \eqref{eq:lowerpower}
is a weak form of Brian\c con--Skoda
\cite[Chapter~13]{SH}. Here is a direct verification.
For $f$ integral over $I^M$ its integral equation gives
$f^l\in I^{M(l-c)}$ for all large $l$ and a fixed $c$,
by reduction of its powers. For $l=p^j$ sufficiently
large this lies in $I^{(M-1)l}$. In a product of
$(M-1)l$ generators, dividing the $u$ exponents by $l$
and rounding down leaves a sum at least $M-u-1$.
Thus $f^l$ belongs to the ideal generated by $l$th
powers of elements of $I^{M-u-1}$. The monomial basis
of $R$ over $R^l$ gives $f\in I^{M-u-1}$. The displayed
length formula follows from the associated graded
ring of a parameter ideal generated by a regular sequence.

Represent classes modulo $\overline{J^M}$ by polynomials
of degree $<DM$, since $\mathfrak m^{DM}\subset J^M$.
Degrees below $2M$ contribute at most
$\binom{2M+u-1}{u}$ dimensions. For the remaining
polynomials $f\in\mathfrak m^{2M}$ consider the $u$
charts of the blowup of the origin. On one of them put
$x_i=t$, $x_j=t z_j$ for $j\ne i$ and $y=(t,z)$.
Write
\[
   f^*=t^{-2M} f(x(t,z)),\qquad
   \mathfrak a=(t^{-2}g(x(t,z))\mid g
                \text{ a chosen generator of }J)\subset L[y].
\]
These are polynomials, with $\deg f^*\le2DM$ and
generator degrees at most $2D$. In fact each monomial
of degree $d$ contributes at most $d$ to the degree
in $z$ and at most $d$ to the degree in $t$.
The ideal $\mathfrak a$ contains $t^{D-2}$.
Modulo $t$ its generators give the dehomogenized
quadrics $W$. At each common zero of $\mathfrak a$,
at least $u-b$ of the transformed equations have
independent differentials in $z$.

For the rank tests use only the transforms of at most
$u$ generators if their quadrics already satisfy
the rank hypothesis. For arbitrary $W$ we justify
the same chart count as follows. The common zero set
$Z$ in $\mathbb P^{u-1}$ has dimension at most $b-1$
by the rank hypothesis. At a point of rank exactly
$u-b$ the failure of $u$ general combinations to have
rank $u-b$ costs $b+1$ conditions on the combinations,
by the determinantal codimension. At higher rank
the cost is at least as large, by projecting the value
space onto $u-b$ dimensions. The incidence over $Z$
therefore misses a general choice. Lift such $u$
combinations of $W$ to generators or elements of $J$
of degrees at most $D$. If $u=b$ no choice is needed.

On each chart write $H_i(t,z)$ for these $u$ divided
polynomials. Use the nonzero minors $\Delta$ of size $u-b$
of $(\partial H_i/\partial z_j)(t,z)$ \emph{before} setting $t=0$.
There are at most $\binom ub^2$ choices, including
the empty minor if $u=b$. Their principal open sets cover
$V(\mathfrak a)$, since $t=0$ on this set. On each open set take as the first
$u-b$ coordinates $\xi_i$ the selected transforms
and complete by the unused coordinate functions of
$y$. Their determinant is $\pm\Delta$.
The maps to be counted are
\begin{equation}\label{eq:chart}
 f\longmapsto f^*\bmod \mathfrak a^M
                      \quad\text{in } L[y]_\Delta/\mathfrak a^M .
\end{equation}
Their common kernel on polynomials of degrees from $2M$ to
$DM-1$ is contained in the kernel of passage to
$R/\overline{J^M}$. Thus summing their ranks suffices.
To see the inclusion, suppose all these maps vanish.
Only valuations centred at the origin matter since
$\mathfrak m^D\subseteq J$. Each such valuation can be
tested on a chart with $x_i$ of minimum value, so
all $z_j$ have nonnegative value. At its centre on
the chart the transformed ideal is the unit ideal
or a chosen minor is a unit. In either case the value
of $f^*$ is at least $M$ times the value of
$\mathfrak a$. Restoring the factors of $t$ gives
the valuative criterion. This argument also works for
valuations of the completed local ring, since all
expressions tested are polynomials and their chart
localizations.

\smallskip
\noindent\emph{The dimension on one open set.}
Apply Lemma~\ref{lem:cartier} with degree parameter
$2D$ to $f^*$. For the coefficient degrees use
$\deg f^*\le2DM\le2p$ and
\[
 \deg C(\Delta\,\xi^{\rho-\alpha} f^*)
     \le \frac{u(2D-1)+u(p-1)2D+2p}{p}
     \le 2uD+2\le B.
\]
Only multi-indices with
$\alpha_1+\cdots+\alpha_{u-b}<M$ can contribute,
since the first $u-b$ coordinates lie in $\mathfrak a$.
There are at most
\[
                    \binom{M+u-b-1}{u-b}\,p^b
\]
of these indices. Moreover the $p$th power of a
coefficient only depends, modulo $\mathfrak a^M$,
on the coefficient modulo $(t)+\mathfrak a$.
Indeed $t^p\in\mathfrak a^M$ by $(D-2)M\le p$,
and $p\ge M$. Multiplication by $\Delta^p$ is
invertible on the open set.

To bound the dimension of these coefficient classes,
homogenize the polynomials in $z$ through degree $B$
using the chart coordinate $x_i$. Their images are
a quotient of the degree $B$ part of $L[x]/(W)$,
where $(W)$ is the homogeneous ideal of the quadrics.
Take any monomial initial ideal. At most $Q$ monomials
of degree two are standard. A standard monomial
supported on $j$ variables has all $\binom j2$ mixed
pairs standard, so $j\le h$. Counting supports and
exponents gives at most
$\sum_{j\le\min(h,u)}\binom uj(B+1)^j\le A$ possibilities.
This bound uses the entire quadratic scheme.
Taking $p$th powers preserves the dimension of the
span over the perfect field or decreases it after
passing to the quotient. Thus the rank of
\eqref{eq:chart} is at most
$A\binom{M+u-b-1}{u-b}p^b$.

Combining all the maps yields
\[
 e\binom{M-2}u\le\binom{2M+u-1}u+
 u\binom ub^2\,A\,\binom{M+u-b-1}{u-b}p^b .
\]
Let $p$ tend to infinity through the specializations,
keeping $u,b,Q,D,e$ fixed. Since $p/M\to D$,
division by $M^u/u!$ proves \eqref{eq:blow}.
If there is no common projective zero then the
transformed ideal is a unit on each chart and the
additional term is unnecessary.
\end{proof}

\section{The corank of a maximizing family}\label{sec:gap}

Every family below has stable degree bounds $D_i\ge q+1$.
By Corollary~\ref{cor:stab} we may truncate to a common
order at least $q+1$ or freely increase these bounds.
We work in characteristic zero.

\subsection{Elimination and stabilization in dimension}

\begin{proposition}\label{prop:ambient}
Let $q\ge1$ and $U=\lfloor\sqrt q\rfloor$. For every $n\ge U$,
the set of generic lengths at cost at most $q$ is the same
as in $U$ variables, even when sorted by linear corank.
In particular $M(n,q)=M(U,q)$.
\end{proposition}
\begin{proof}
A tuple of linear corank $u$ costs at least $u^2$, so $u\le U$.
Corank zero gives length one. For $u\ge1$ choose a common
jet order $L\ge q+1$. On an exact rank chart with an invertible
minor of size $n-u$, eliminate the corresponding variables using
the corresponding smooth equations. The other $u$ rows restrict
to $u$ series in the free variables with no constant or linear term.

This is a product projection in algebraic coordinates on the chart.
Keep the linear matrix, the higher coefficients of the smooth
equations and all higher coefficients in the other rows involving
an eliminated variable. Solving the smooth equations through order
$L$ uses only the inverse pivot matrix and polynomial operations.
The remaining pure coefficients enter the restricted jets by
translation. Thus one factor of the chart is the entire space of
$u$ residual jets of orders $2,\ldots,L$. The other factor is
irreducible. An empty pivot is allowed.

A family of cost at most $q$ projects to a residual family of
cost at most $Q=q-u^2$ in that factor. Viewed in the space
of all vanishing $u$-tuples, its cost is at most $q$.
By Corollary~\ref{cor:stab} and Lemma~\ref{lem:length},
any lift of its geometric generic jet has the same length.
Thus the residual image closure has the original length by
elimination. Conversely pull this closure back by the product
projection on a rank chart of the same corank in any number
$n'\ge u$ of variables. Its cost is $u^2$ plus the residual
cost and its generic length is unchanged. Taking $n'=U$
and reversing the roles proves the claim.
\end{proof}

\subsection{Finite quadratic base loci}

We use a special case of the local B\'ezout formula of
Bo\v{d}a and Schenzel \cite[Theorem~1.3]{BS}.
For $u\ge2$ a nonempty finite base of the quadrics implies that
their homogeneous quotient has dimension one. After an invertible
general row change every row has order two, and all chart rings
are regular. The chart multiplicities in that formula are then
local lengths summed by inclusion--exclusion. We give the curve
argument for this case, also allowing $u=1$.

\begin{lemma}[Finite base on the exceptional divisor]
\label{lem:one}
Take $u$ functions of order at least two in $u$
variables. Suppose their ideal is primary at zero
and their quadrics have a nonempty finite projective
base locus $Z$. On the blowup divide the pullbacks
by the square of a local equation of the exceptional
divisor, obtaining a system $G$. Then
\begin{equation}\label{eq:one}
   \ell(R/I)=2^u+\sum_{P\in Z}
                      \ell(\mathcal O_{\mathrm{Bl},P}/(G)).
\end{equation}
If the linear rank of $G$ at one such point is
at most $u-b$, its contribution is at least $2^b$.
\end{lemma}
\begin{proof}
Take $u-1$ general combinations of the original
equations. Their quadrics cut a projective scheme of
dimension zero by the base locus hypothesis and
successive general sections off the base. Its length
is $2^{u-1}$ by the complete intersection formula.
The initial quadrics are a regular sequence, so the
curve cut by the combinations has multiplicity
$2^{u-1}$ at zero. For $u=1$ this is the uncut line.
Let $C$ be this local complete intersection curve.
On the blowup let $C'$ be cut out by the divided combinations.
At a point of $C'$ on the exceptional divisor, adjoining its
local equation $t$ to the divided combinations gives a system
of parameters in a regular local ring of dimension $u$.
Hence $t$ is regular on $C'$ there. The map $C'\to C$
is an isomorphism off the closed point, and it is proper with
finite fibres, hence finite. If $A$ is the local ring of $C$
and $B$ the finite algebra of $C'$, then $A\to B$ has kernel
and cokernel of finite length. The kernel is zero since $A$
is Cohen--Macaulay of dimension one.

Complete the chosen rows to an invertible constant row transformation
and write $g$ for the last combination. Multiplication by $g$ is
injective on $B$ since $C'$ is Cohen--Macaulay and $g$ has
zero-dimensional zero set there. On $B/A$ its kernel and
cokernel have equal length. Thus $\ell(A/gA)=\ell(B/gB)$.
Locally over zero write $g=t^2G_u$ with $G_u$ the last
divided combination. The local length is twice the length
modulo $t$ plus the length modulo $G_u$. Summing the former
lengths before doubling gives $2^{u-1}$, and the latter
contributions occur precisely at $Z$. This proves
\eqref{eq:one}, including nonreduced curves.
At each mark, eliminating the independent linear equations
leaves at least $b$ variables with
equations of order at least two. Monotonicity of
multiplicity gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:independent}
At the geometric generic point of a family of $u$-tuples of
order at least two and cost at most $Q$ in that space, if
$0\le Q\le u$ the distinct common projective zeros of the
quadrics are linearly independent and number at most $Q$.
\end{lemma}
\begin{proof}
A minimal dependent set consists of $r$ independent points
and one more in their span, with $2\le r\le u$. Such a tuple
of points varies in dimension at most $r(u-1)+r-1=ru-1$.
The $r+1$ evaluations on quadrics are independent. Make the
first points coordinate points. The coordinate squares separate
them and some mixed product is nonzero at the last point and
zero at the others. Vanishing of all rows thus costs at least
$u(r+1)-(ru-1)=u+1$, a contradiction. This implies finiteness.
For $k$ independent points vanishing costs at least
$uk-k(u-1)=k$, giving $k\le Q$.
\end{proof}

\begin{lemma}\label{lem:scheme}
Let a space $W$ of quadrics of codimension at most $Q\ge1$
in $u$ variables define a finite scheme $Z$ in
$\mathbb P^{u-1}$. With $h=1+\lceil\sqrt{2Q}\rceil$ one has
\[
       \ell(Z)\le\sum_{j=0}^{\min(h,Q-1)}
                             \binom{Q-1}{j}^{\!2}.
\]
\end{lemma}
\begin{proof}
Assume $Z$ nonempty. Choose $x_0$ avoiding its support and
let $T$ be its coordinate algebra in the chart $x_0=1$.
By homogenization the images in $T$ of all polynomials of
degree at most two span a space of dimension at most $Q$.
After an affine coordinate change the images of
$1,w_1,\ldots,w_s$ form a basis of the affine linear images,
$s\le Q-1$, and all other coordinates map to zero. Setting
those coordinates to zero gives a presentation of $T$ by the
restricted equations of $W$.

Their degree-two parts in $w$ have no common projective zero,
since such a zero would lie on $x_0=0$ in the original scheme.
For $s>0$, take $s$ general combinations of these parts.
They form a homogeneous regular sequence with quotient
Hilbert series $(1+t)^s$. The ideal of highest-degree forms
of the affine ideal contains this sequence. Hence in a
degree-compatible monomial order every standard monomial
has degree at most $s$. At most $Q$ standard monomials have
degree two, so each standard monomial has support size
$j\le h$ by counting mixed pairs. For a fixed support the
number of positive exponent lists of sum at most $s$ is
$\binom sj$. Summing over supports gives the claim, also
for $s=0$ when $T$ is the ground field.
\end{proof}

\subsection{A bound depending only on the remaining cost}

\begin{lemma}[Residual codimension]\label{lem:residual}
Suppose a family of $n$ equations vanishing at
zero has codimension at most $q$ and generic linear
corank $u\ge1$ on the source, that is, the linear
rank is $n-u$. Let $e$ be its generic multiplicity
and $Q=q-u^2$. With the stable degree bounds,
\begin{equation}\label{eq:residual}
 0\le e-2^u\le (Q+2)^{32\sqrt Q}.
\end{equation}
If $Q=0$, then $e=2^u$.
Also
\begin{equation}\label{eq:coarse}
                      \log_2 e\le u+16 Q^{1/3}.
\end{equation}
For $u=0$ one has $e=1$.
\end{lemma}
\begin{proof}
The matrix rank condition has codimension $u^2$.
The remaining terms in the cost and product estimates
\eqref{eq:cost} and \eqref{eq:product} give \eqref{eq:coarse}.
Indeed $h_2\le(2Q)^{1/3}$, $h_3\le(6Q)^{1/4}$
and at most $Q$ positive terms follow the first.
For $Q\ge1$,
\[
 \log_2 e-u\le h_2\log_2(3/2)+h_3\log_2(Q+2)
 \le (1.3+1.6\cdot9)Q^{1/3}.
\]
Here $\log_2(Q+2)\le9Q^{1/12}$ follows from $Q+2\le3Q$
and $\max_{x\ge1}x^{-1/12}\log_2 x=12/(\exp(1)\log 2)$.
For $Q=0$ the product is at most $2^u$.

Use the product projection of Proposition~\ref{prop:ambient}
at corank $u$, increasing the common jet order if necessary.
The residual cost is at most $Q$, and elimination preserves
the generic length $e$.
Write $I$ for the residual parameter ideal at the
geometric generic point of this image, with polynomial
representatives. Viewed among all vanishing tuples
in $u$ variables the codimension is at most $u^2+Q$.
Proposition~\ref{prop:closure} gives
\[
 \ell(R/\overline I)\le 1+u+Q,\qquad
       \mathfrak m^{Q+2}\subseteq\overline I
                         \subseteq\mathfrak m^2 .
\]
The last inclusion follows by the order valuation, and
$\ell(\mathfrak m^2/\overline I)\le Q$ gives the first
inclusion of ideals by Nakayama's lemma. Thus $W(\overline I)$ has codimension at most $Q$
in degree two by counting the first three graded
pieces. We also need a rank bound. For a fixed
projective point, simultaneous vanishing of the
$u$ initial quadrics imposes $u$ independent conditions.
Their $u$ by $u-1$ matrix of derivatives in projective
coordinates is still free. Rank at most $u-b'$ costs
another $b'(b'-1)$ conditions for $1\le b'\le u$.
After varying the point the cost is at least
$1+b'(b'-1)$. This count applies to the initial
quadrics of the equations, which are included in
$W(\overline I)$. Hence at every common projective
zero the latter has rank at least $u-b$ for
\[
            b=\min\{u,1+\lceil\sqrt Q\rceil\}.
\]
For $Q=0$ there is no common projective zero and $e=2^u$.
For $Q>u$ apply Proposition~\ref{prop:blow} to
$J=\overline I$ and $D=Q+2$. Here $Q\ge2$, $b,h\le3\sqrt Q$
and $u+B+2\le2D^2\le D^{5/2}$. Using
$\binom ub\le u^b$ and $u!/(u-b)!\le u^b$, the bound in
\eqref{eq:blow} is at most
\[
                 D^{1+4b+5(h+1)}\le D^{32\sqrt Q}.
\]

It remains to treat $1\le Q\le u$. Put $J=\overline I$.
The quadratic base is finite by Lemma~\ref{lem:independent}.
If it is empty, the $u$ initial quadrics are a homogeneous
regular sequence, so $e=2^u$. Assume it is nonempty.
At each of its points $P$, let $G,H$ denote the ideals of
the divided transforms of $I,J$ respectively, in the
completed local ring $B$ of the blowup with exceptional
parameter $t$. The equality $J^{v+1}=I J^v$ for some $v$
pulls back, after cancelling $t^{2(v+1)}$, to
$H^{v+1}=GH^v$. Thus $G$ reduces $H$, and they have the same
radical. In particular the scheme $Z$ of the quadrics $W(J)$
has exactly these points as support, and $B/(H,t)$ is its
local algebra at $P$. Since $t^Q\in H$, successive powers
of $t$ give
\[
                 \ell(B/H)\le Q\,\ell(\mathcal O_{Z,P}).
\]
Among the divided equations of $I$ at least $u-b$ have
independent linear parts, by the rank count for the original
quadrics. Quotient by these $u-b$ equations to get a regular
ring of dimension $b$. The remaining $b$ equations form a
parameter ideal and still reduce the image of $H$. Therefore
Lech's inequality in this ring gives
$\ell(B/G)\le b!\,\ell(B/H)$. Lemmas~\ref{lem:one}
and~\ref{lem:scheme} now yield, with $D=Q+2$,
\[
  e-2^u\le b!\,Q\,\ell(Z)
     \le D^{b+2+2h}\le D^{32\sqrt Q}.
\]
Indeed $b\le D$, $b\le3\sqrt Q$, $h\le4\sqrt Q$ and the
sum in Lemma~\ref{lem:scheme} has at most $Q$ terms,
each at most $D^{2h}$. In particular, for bounded $Q$
the estimate is independent of the number of variables.
\end{proof}

\begin{proof}[Proof of the upper bound and gap in Theorem~\ref{thm:floor}]
The construction of linear corank $U$ with general residual
quadrics costs $U^2$ and gives $2^U$. Let $U\ge2^{64}$.
Consider any family of cost at most $q$ and multiplicity
$e\ge2^U$. Its linear corank $u$ satisfies $1\le u\le U$.
Put $z=U-u$. By \eqref{eq:coarse},
\[
       Q=a+z(U+u)\le 2U(1+z),\qquad z\le16 Q^{1/3}.
\]
If $z\ge1$, then $z^3\le8192U(1+z)\le16384Uz$,
so $z\le128\sqrt U$. Thus $Q+2\le260U^{3/2}$, also for $z=0$.
It follows that
\begin{equation}\label{eq:gap}
 32\sqrt Q\log_2(Q+2)
   \le 544\,U^{3/4}\big(9+\tfrac32\log_2 U\big)<7U/8.
\end{equation}
Indeed the middle expression divided by $U$ decreases for
$U\ge2^{64}$ and $544\cdot105<7\cdot2^{16}/8$.
If $u<U$, \eqref{eq:residual} now gives
$e\le 2^{U-1}+2^{7U/8}<2^U$, a contradiction.

A maximizer therefore has $u=U$, so $Q=a\le2U$.
A second use of \eqref{eq:residual} proves the upper
bound in \eqref{eq:increment} and equality at $a=0$.
At $q=m^2-1$ one has $U=m-1$ and $a=2U$.
For $m\ge2^{64}+1$, \eqref{eq:gap} bounds the maximum
by $2^{m-1}+2^{7(m-1)/8}<2^m$, while cost $m^2$
allows linear corank $m$ when $n\ge m$.
Monotonicity in $q$ follows by comparing the two
maxima at common sufficiently high degrees. This
proves the inverse assertion.
\end{proof}

For comparison, the coarser argument alone allows
errors of order $\sqrt U$ in the maximizing corank.
The order of application of the two estimates matters.
The first restricts the residual codimension until
the additive bound becomes effective. The second
recovers the exact integer corank.

\section{The lower increment on the exceptional divisor}\label{sec:lower}

We give two constructions for the increment, followed by the
first exact values. By Proposition~\ref{prop:ambient} we can
work in $u=U$ variables, with all linear terms zero. This costs
$u^2$. We may use jets through at least degree $\max(q+1,5)$.

\begin{proof}[Lower bounds in Theorem~\ref{thm:floor}]
Assume $1\le a\le 2u$. Mark a direction $P\in\mathbb P^{u-1}$
and require the $u$ quadrics to vanish there. With $P$ the first
coordinate point and $x=t(1,z)$, the divided tuple is
\[
           G(t,z)=F_2(1,z)+tF_3(1,z)+t^2F_4(1,z)+\cdots .
\]
Here $F_j$ denotes the vector of homogeneous parts of degree $j$.
The constant vector and the entire $u$ by $u$ linear matrix
are independent parameters. The pure quadratic terms in $z$
are free even after fixing these data. At any other projective
point some coordinate other than the first is nonzero, so
its square gives an independent value in each row. As that
point varies in dimension $u-1$, a general such system has
no second common direction. Thus forgetting $P$ saves $u-1$
conditions. The incidence constructions below are irreducible
on coordinate charts, by the matrix rank stratification and
the indicated independent coefficient choices.

First impose linear corank $b=\lfloor\sqrt{a-1}\rfloor$ on
the divided matrix at $P$. Including the condition on the
constant vector, the net cost beyond $u^2$ is $1+b^2\le a$.
The quadratic terms in $z$, the $tz$ terms from the cubics
and the $t^2$ terms from the quartics are all free. After
elimination of the smooth equations this gives general
initial quadrics in $b$ variables, of multiplicity $2^b$,
including length one when $b=0$. The original zero is
isolated by Corollary~\ref{cor:stab}. Thus
Lemma~\ref{lem:one} gives the first construction.

Second, take the angular derivative matrix of the first
$u-1$ rows invertible and solve these rows for $z=z(t)$.
In the last divided row the coefficient of $t^j$, $j\ge1$,
can be prescribed using the coefficient of $x_1^{j+2}$ in
the last original row. It enters with coefficient one and
does not affect the earlier terms. Require the first $a-1$
of these coefficients to vanish, and the next to be nonzero.
We have $a+2\le q+1$. This adjustment imposes no restriction
on the quadrics, so the unique direction argument still applies.
The net cost is $1+(a-1)=a$ and the local contribution is $a$.
This proves the lower bound in \eqref{eq:increment}.
\end{proof}

\subsection{The first three costs after a square}

\begin{proof}[Completion of Theorem~\ref{thm:floor}]
It remains to prove the upper bound $2^u+a$ for
$1\le a\le3$. Take $U=u$ sufficiently large for the corank
conclusion of Section~\ref{sec:gap} and $u\ge3$. In a maximizing
family all linear terms now vanish. By Lemma~\ref{lem:independent}
the distinct common directions are independent and their number
$k$ is at most $a$. If $k=0$ the initial quadrics give length
$2^u$. Otherwise mark and order all $k$ points, a finite choice.

For fixed independent marks, take them to be coordinate points
$e_1,\ldots,e_k$. Vanishing there costs $ku$, of which at most
$k(u-1)$ can be recovered by varying the marks. Thus at most
$a-k$ further conditions are available in the coefficient fibre.
All the counts below are uniform over the marks, so they
also hold for a family that does not dominate the space of marks.
Write $A_i$ for the divided linear matrix at $e_i$. Its angular
columns are the coefficient vectors of $x_i x_j$, $j\ne i$.
The radial column is the coefficient vector of $x_i^3$.
For each $i$ the matrix is free after imposing the marked values.

A corank of at least two costs four further conditions and
is impossible. For $k=3$ all $A_i$ must be invertible. For
$k=2$ the two matrices share just one column. If it vanishes
the cost is $u$. Otherwise, with that column fixed, making
both matrices singular costs two independent conditions.
Thus at most one mark can have local length greater than one.

Consider such a mark, if present. If its angular block has full
rank, solve $u-1$ divided rows for $z(t)$ as above, permuting
rows if needed. Length at least $l$ requires at least $l-1$
further conditions for $1\le l\le4$ by the same pure-power
coefficients, which are unrestricted by all marked values.
These conditions are counted from the marked values. The
first already expresses singularity of the full matrix, by
taking the Schur complement of the invertible angular block.
Hence the length is at most $1+a-k$.
If the angular block drops rank, this alone costs two, forcing
$k=1$, $a=3$. The full matrix has corank one with kernel tangent
to $t=0$. The quadratic term along the kernel, projected to the
one-dimensional cokernel, is free because the pure quadratic
terms in $z$ are unrestricted. Vanishing would cost a third
condition beyond the mark. After eliminating the smooth rows, the indicated projection
is exactly the quadratic coefficient of the last row. The length
is therefore two.
In all cases the sum in \eqref{eq:one} is at most $a$,
proving \eqref{eq:floor}.
\end{proof}

\begin{example}[An explicit check of the additional length]
For $0\le b<u$ take variables $t,x_1,\ldots,x_{u-1}$
and equations
\[
 x_i^2+t x_i\quad (1\le i\le u-1-b),\qquad
 x_i^2\quad (u-b\le i\le u-1),\qquad
 t^3+\sum_{i=1}^{u-1}x_i^2 .
\]
The first $u-1$ leave a free module of rank $2^{u-1}$
over $\mathbb C[[t]]$ on the squarefree monomials.
In order of increasing support size, multiplication
by the last equation is triangular. On the monomial
indexed by a subset $A$ the diagonal entry is
$t^3+t^2\#(A\cap\{1,\ldots,u-1-b\})$. Exactly $2^b$
entries have order three, all others order two.
The determinant order is $2^u+2^b$. This verifies
the addition of lengths directly, while the preceding
incidence argument supplies the codimension bound.
\end{example}

For a check with two directions consider, for $r,l\ge1$,
\[
           xy+z^2,\qquad xz+y^{r+2},\qquad yz+x^{l+2}.
\]
The common directions are the $x$- and $y$-axes. In the
$x$-chart the first two divided rows are $Y+Z^2$ and
$Z+t^r Y^{r+2}$, so they give $Y=Z=0$ locally.
The last row gives $t^l$. In the $y$-chart the roles
are reversed. The zero is isolated, since any curve of
zeros would meet the exceptional divisor at one of these
isolated points. Formula~\eqref{eq:one} gives length $8+l+r$.

For all sufficiently large $U$ and every $n\ge U+1$, the maximum at $U^2+1$
already exceeds the maximum at $U^2$. Even at $U^2+2U$ the
increment remains $o(2^U)$. At the next square the corank increases by one and
the leading term doubles. This is why the continuous normalization
in Corollary~\ref{cor:ratio} retains the fractional part
of $\sqrt q$.

\section*{AI use declaration}
OpenAI's ChatGPT assisted with mathematical arguments, literature
searches, construction and checking of examples, and preparation
of the text.


\begin{thebibliography}{99}

\bibitem{BDF}
F.~Bihan, A.~Dickenstein and J.~Forsg{\aa}rd,
\emph{Sparse systems with high local multiplicity},
J. Lond. Math. Soc. (2) \textbf{111} (2025), e70106.
\href{https://doi.org/10.1112/jlms.70106}{DOI}.

\bibitem{BN}
G.~Binyamini and D.~Novikov, \emph{Multiplicity operators},
Israel J. Math. \textbf{210} (2015), 101--124.
\href{https://arxiv.org/abs/1309.1868}{arXiv:1309.1868}.

\bibitem{BF}
C.~Bivi\`a-Ausina and T.~Fukui,
\emph{Mixed \L ojasiewicz exponents, log canonical thresholds of
ideals and bi-Lipschitz equivalence},
\href{https://arxiv.org/abs/1405.2110}{arXiv:1405.2110} (2014).

\bibitem{BS}
E.~Bo\v{d}a and P.~Schenzel, \emph{Local Bezout estimates and
multiplicities of parameter and primary ideals},
J. Algebra \textbf{488} (2017), 42--65.
\href{https://arxiv.org/abs/1702.03704}{arXiv:1702.03704}.

\bibitem{EV}
H.~Esnault and E.~Viehweg, \emph{Lectures on Vanishing
Theorems}, DMV Seminar, vol.~20, Birkh\"auser, Basel, 1992.
\href{https://doi.org/10.1007/978-3-0348-8600-0}{DOI}.

\bibitem{GK}
A.~Gabrielov and A.~Khovanskii, \emph{Multiplicity of a
Noetherian intersection}, in \emph{Geometry of Differential
Equations}, Amer. Math. Soc. Transl. Ser.~2, \textbf{186}
(1998), 119--130.
\href{https://www.math.purdue.edu/~gabriea/noether.pdf}{Authors' text}.

\bibitem{Hic}
M.~Hickel, \emph{Fonction asymptotique de Samuel des sections
hyperplanes et multiplicit\'e}, J. Pure Appl. Algebra
\textbf{214} (2010), 634--645.
\href{https://doi.org/10.1016/j.jpaa.2009.07.015}{DOI}.

\bibitem{Lech}
C.~Lech, \emph{Note on multiplicities of ideals},
Ark. Mat. \textbf{4} (1960), 63--86.
\href{https://doi.org/10.1007/BF02591323}{DOI}.

\bibitem{Puk2012}
A.~V.~Pukhlikov, \emph{On the multiplicity of solutions of a
system of algebraic equations}, Proc. Steklov Inst. Math.
\textbf{276} (2012), 234--249.
\href{https://doi.org/10.1134/S0081543812010208}{DOI}.

\bibitem{Puk}
A.~V.~Pukhlikov, \emph{The Gabrielov--Khovanskii problem
for polynomials}, Arnold Math. J. \textbf{2} (2016),
29--68. \href{https://doi.org/10.1007/s40598-015-0031-5}{DOI}.

\bibitem{SH}
I.~Swanson and C.~Huneke, \emph{Integral Closure of
Ideals, Rings, and Modules}, London Math. Soc. Lecture
Note Ser. \textbf{336}, Cambridge University Press, 2006.
\href{https://www.math.purdue.edu/~iswanso/book/index.html}{Authors' page}.

\end{thebibliography}
\end{document}